\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}

\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The adaptive depth of masked sampling},
pdfsubject={Parallel sampling, masked generative models and sequential Monte Carlo}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\KL}{D_{\rm KL}}
\newcommand{\TV}{d_{\rm TV}}

\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ch}{\operatorname{ch}}

\newcommand{\cT}{\mathcal T}
\newcommand{\cX}{\mathcal X}
\newcommand{\F}{\mathbb F}
\newcommand{\Hist}{\mathsf H}

\newcommand{\suc}{\mathsf M}
\newcommand{\aux}{\mathsf T}

\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The adaptive depth of masked sampling\par}
\vspace{.45em}
{\large Sharp bounds under bounded dependence across a tree\par}
\vspace{.8em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\vspace{.3em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
How many rounds does it take to sample a sequence from predictions of one token given any subset of the others? Suppose at every split of a balanced binary tree the two child fragments satisfy $P(x,y)\le C P(x)P(y)$ after marginalizing exterior coordinates. For fixed $C\ge2$ and a per-round budget of $n^a$ single-site queries for any fixed $a>1$, the worst-case depth at fixed total variation error in $(0,1)$ is $(1+o(1))\log n/\log\log n$. Matching conditional requests to a common pool of proposals gives the upper bound with $n^{1+o(1)}$ queries and vanishing total variation and forward relative entropy. The lower bound permits arbitrary randomized computation and revision, even on binary laws of sibling rank two. On hidden cosets, including the hard family, random products of accepted fragments give the same depth with $n^{1+o(1)}$ queries and exact sampling on success. For binary affine laws this works with uniform prediction errors strictly below $1/4$. At equality the worst-case error tends to one even if every one-site marginal is known. Separately, full-product resampling admits relative entropy and total variation bounds in terms of prefix ranks without a ratio cap.
\end{abstract}

\section{Introduction}

A sequence can have just one bit of interaction across each split and still be difficult to generate in parallel. Consider two halves with a single condition, that a parity computed on the left must equal a parity computed on the right. A pair of independent proposals satisfies that condition with probability one half if each parity is fair. The likelihood ratio is then at most two. Now put a different hidden condition at every level of a known tree. Which conditions can be discovered simultaneously?

The answer depends on what a query returns. We study a model that predicts any one token given values for an arbitrary set of the others. A query may use a hypothetical context. An algorithm can score a completed fragment by submitting all its chain-rule queries in one batch. It can also discard a fragment or change every proposed token. These freedoms make lower bounds for decoders that irrevocably assign tokens insufficient here.

Our upper and lower bounds meet for a simple class of distributions. An algorithm can combine about $\log n$ smaller fragments in one round. Combining them on too many consecutive levels at once hides constraints that cannot be located by any polynomial batch of queries. Two issues are central to the argument.
\begin{itemize}
\item A local rejection or importance sampler can pay a polynomial price at every level. Multiplying those prices would invalidate the query bound. We keep a common number of particles throughout the tree. A two-sample calculation shows that only branching vertices of a certain pruned tree contribute a dependence factor.
\item The hard instance must hide information even from queries made on unlikely contexts. A construction with affine constraints can do this while keeping an explicit tree and bounded density ratios. Each constraint sees a large remaining space of completions, unless many smaller constraints already make the query infeasible.
\end{itemize}

The hard family also suggests an algorithm. Uniform affine laws allow us to combine accepted fragments by taking random sums of their differences. A list of logarithmic length need not span the full space of valid words. It suffices for the list to behave well under the distinctions that the unobserved part of the word can make. We prove this property for unknown cosets in any fixed finite group, then use symmetry to obtain exact uniform sampling conditional on success.

At fixed error the particle sampler spends $n^{2+o(1)}$ queries, scoring a nearly linear number of proposed words over intervals of total length at most $n$ per grouped level. Appendix~\ref{app:pool} gives a different rule. A common stream of right fragments serves many left fragments. Each successful match consumes a distinct right entry. The average likelihood ratio across the remaining requests permits a pool of polylogarithmic size throughout the tree. This reduces the query exponent to one without using algebraic structure.

A separate result treats arbitrary low prefix rank, where even one ratio may be unbounded. That algorithm uses more queries per merge. We give bounds on the dependence of its particle count on rank and sequence length, compare two resampling methods, and quantify the effect of errors in the predictions used by the first algorithm.

\section{Experiment and main theorem}\label{sec:main}
Let $P$ be a distribution on $\cX^n$, $n\ge2$, for a finite alphabet $\cX$. The query $(i,S,z_S)$ with $i\notin S$ returns the entire vector $P(X_i=\cdot\mid X_S=z_S)$ when the event conditioned on has positive probability. On zero-probability events the oracle may give any fixed probability vector. It provides no other information. The upper bounds are uniform over the allowed replies on null contexts. For the binary lower bound we use a fixed fair reply there. Multiple requests with a common context each count toward width. In particular we have no iid training samples from $P$. A round can submit any list of queries chosen using private randomness and the answers to all previous rounds. The algorithm returns a single word. Its output law $Q$ averages over all its internal randomness. Depth is a hard cap on adaptive rounds. Query complexity counts individual single-site requests. We allow exact probability arithmetic and charge no round for local work.

\paragraph{Local dependence.}
Use the ordered binary tree obtained by recursively bisecting intervals as evenly as possible. Each vertex $v$ indexes an interval. For children $a,b$ let $P_v,P_a,P_b$ be their \emph{unconditional} marginal laws. Our first assumption is
\begin{equation}\label{eq:local}
             P_v(x,y)\le C P_a(x)P_b(y)
       \quad\text{at every split and for every }(x,y).
\end{equation}
Sibling rank is the ordinary matrix rank of $[P_v(x,y)]_{x,y}$. Prefix rank is the maximum rank of the probability matrix between the first $i$ and remaining $n-i$ tokens over all $i$. A prefix rank bound implies the same sibling rank bound by summing out exterior coordinates. Neither rank assumption alone bounds the largest ratio. A repeated binary symbol of probability $p$ has ratio $1/p$ on the rare diagonal. Conversely, even a matrix arbitrarily close in relative error to a product can have full rank.

Logs in entropy and divergence are natural. We use $\TV(P,Q)=\sup_E|P(E)-Q(E)|$, $\KL(P\|Q)=\sum_x P(x)\log(P(x)/Q(x))$, and
\[
            d_n=\frac{\log_2 n}{\log_2\log_2 n}
\]
for large $n$. The accessible contexts include arbitrary subcubes of the word space.

\begin{theorem}[Sharp leading depth]\label{thm:sharp}
Fix a constant $C\ge2$.
\begin{enumerate}
\item For all laws satisfying \eqref{eq:local} and any $0<\epsilon<1$, one algorithm achieves both $\TV(P,Q)\le\epsilon$ and $\KL(P\|Q)\le\epsilon$ in $(1+o(1))d_n$ rounds with at most $n^{1+o(1)}(1/\epsilon)^{o(1)}$ queries in total.
\item Fix any $a>0$ and $0<\eta<1$. Any family of algorithms with at most $n^a$ queries per round and at most $(1-\eta)d_n$ rounds has worst-case TV error tending to one. This holds already for $C=2$, binary words, sibling ranks at most two and prefix ranks at most $2n$. Even the probability of finding a word in the support tends to zero on some such inputs.
\item On strictly positive laws with $C=3$, sibling ranks at most three and prefix ranks at most $2n+1$, the same resource restriction forces worst-case TV error at least $2/3-o(1)$.
\end{enumerate}
\end{theorem}

Thus for any fixed width exponent $a>1$ and fixed error in $(0,1)$ the first two statements give leading constant one. The lower bound concerns worst-case depth. It would be inappropriate to infer the same constant for expected depth because a sampling algorithm can occasionally stop early and return a poor answer. At fixed error the query exponent one is also optimal, by the product example in the closing discussion. No claim is made that a particular pretrained model satisfies \eqref{eq:local}.

\section{Combining many fragments in one round}\label{sec:algorithm}

\paragraph{Grouping levels.}
Starting at the root, collapse $g$ successive levels of the binary tree into a single step. Retain the resulting frontier as children, stopping earlier on any branch that reaches a leaf. Repeat recursively. Call the resulting tree $\cT$. A node $A$ has at most $B=2^g$ children in $\cT$, denoted by $\ch(A)$. On the support of the product of their marginals put
\[
 G_A(x)=\frac{P_A(x)}{\prod_{i\in\ch(A)} P_i(x_i)}
      \quad\text{for internal nodes},\qquad G_A=1\quad\text{at leaves}.
\]
Here $x_i$ is the projection of a block word onto child $i$. Set the internal ratio to zero where its denominator vanishes. Multiplying the binary ratios within the collapsed portion cancels the intermediate marginals at positive words. Consequently
\begin{equation}\label{eq:cap}
       G_A(x)\le D:=C^{B-1}.
\end{equation}
The choice of $g$ must keep this bound affordable.

\paragraph{Weighted algorithm.}
Use independent randomness in disjoint subtrees. Take a positive integer $K$. The same number of particles is used at every node.
\begin{enumerate}
\item At each leaf draw $K$ tokens independently from its marginal and attach unit weights.
\item At an internal node $A$ propose $K$ tuples independently conditional on the child pools. For each tuple, draw one particle from each child with replacement, independently across children, with probability proportional to its weight. Concatenate these fragments into $x$. Give this particle weight $G_A(x)$.
\item Draw one root word proportionally to its weight. If a pool has zero total weight, return a fixed fallback word. For analysis, allow all disjoint subtrees to finish even after a failure.
\end{enumerate}
This is the basic divide-and-conquer importance sampler with multinomial resampling \cite{lindsten,kuntz}. We analyze this familiar algorithm in the oracle model with growing numbers of children. Sampling a tuple requires one index draw per child. There is no enumeration of the $K^{|\ch(A)|}$ possible tuples.

\paragraph{Implementing a merge with the oracle.}
For a proposed word $x$ on $A$, multiply the single-token conditional probabilities down the interval, conditioning each time only on the earlier coordinates \emph{within} $A$. The context values are already fixed. Every query can be issued simultaneously. If $P_A(x)=0$, the first infeasible token has probability zero given a feasible context, so later null-context replies are immaterial. Cache the resulting mass of each word. For the exact oracle, only positive-weight children are selected, so all denominators are positive before failure. Leaves need only one query each. At each group of levels the intervals being scored are disjoint. For $h=\lceil\log_2 n\rceil$ we thus need at most
\[
         1+\lceil h/g\rceil\text{ rounds},\qquad
         n+nK\lceil h/g\rceil\text{ queries}.
\]
For example, at $B=8$ and $C=2$ the local bound on the ratio is already 128. The finite constants in the proof can be large.

\section{A uniform finite-particle bound}\label{sec:moment}
Write $\widehat P_A$ for the normalized weighted pool at node $A$. Put $Z_A=1$ at leaves, and elsewhere let $Z_A$ be the product of all child $Z_i$ times the average weight of the $K$ new proposals. Use
\[
              \gamma_A=Z_A\widehat P_A .
\]
Set $Z_A=0$, $\gamma_A=0$ whenever any failure occurs in this subtree, and allow $\widehat P_A$ to be arbitrary then. We keep the normalizers even though the algorithm need not calculate them.

\begin{lemma}[Second moments]\label{lem:second}
We have $\E\gamma_A=P_A$. For supported $x,y$ define
\[
 F_A(x,y)=\frac{\E[\gamma_A(x)\gamma_A(y)]}{P_A(x)P_A(y)},\qquad
 U_A(x)=\sum_y P_A(y) F_A(x,y).
\]
With empty products equal to one, at every node
\begin{equation}\label{eq:pair}
 F_A(x,y)=\left(1-\frac1K\right)\prod_{i\in\ch(A)} F_i(x_i,y_i)
  +\frac{\ind_{\{x=y\}}G_A(x)}{K P_A(x)}
                         \prod_{i\in\ch(A)} U_i(x_i).
\end{equation}
\end{lemma}

\begin{proof}
The leaf case is the two-index identity for an iid empirical measure. At an internal node the conditional first moment given complete child-subtree histories, including all normalizers and failure indicators, is $G_A(x)\prod_i\gamma_i(x_i)$. Independence and induction give $P_A(x)$. Two distinct proposal indices have conditionally independent values, giving the first term in the second moment. If the indices coincide, $x=y$ is necessary, and the contribution before division by $P_A(x)^2$ is
\[
       K^{-1} G_A(x)^2\prod_i\E[\gamma_i(x_i)Z_i].
\]
Each child is sampled only once for the common tuple, leaving one factor of its mass. As $\E[\gamma_i(x_i)Z_i]=P_i(x_i)U_i(x_i)$ this yields \eqref{eq:pair}.
\end{proof}

\paragraph{Which dependencies are paid for?}
An antichain is a set of nodes with no ancestor-descendant pair. The corresponding fragments are disjoint. If $S$ is a nonempty antichain under a node $v$, then
\begin{equation}\label{eq:antichain}
       P_v(X_A=x_A\ \text{for all }A\in S)
               \le C^{|S|-1}\prod_{A\in S}P_A(x_A).
\end{equation}
Traverse the original binary tree from $v$. If only one child contains selected fragments, marginalize away the other. If both do, sum \eqref{eq:local} over the two relevant events at a cost of $C$. Stop upon reaching a selected node. Exactly $|S|-1$ vertices have two relevant children. The number of levels traversed does not appear in \eqref{eq:antichain}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.78cm,y=.755cm,font=\footnotesize]
\foreach \n/\x/\y in {r/6/3,a/2/2,b/10/2,c/0/1,d/4/1,e/8/1,f/12/1,g/-1/0,h/1/0,i/3/0,j/5/0,k/7/0,l/9/0,m/11/0,n/13/0}{\coordinate (\n) at (\x,\y);}
\foreach \p/\q in {a/d,d/i,d/j,e/k,e/l,f/n,c/g,c/h}
  \draw[gray!50,line width=.75pt] (\p)--(\q);
\foreach \p/\q in {r/a,r/b,a/c,b/e,b/f,f/m}
  \draw[navy,line width=1.35pt] (\p)--(\q);
\foreach \p in {d,g,h,i,j,k,l,n}\fill[gray!55] (\p) circle(2pt);
\foreach \p in {a,f} {\filldraw[fill=white,draw=navy] (\p) circle(2.3pt);}
\foreach \p in {r,b} {\fill[clay] (\p) circle(3pt);}
\foreach \p/\q in {c/1,e/2,m/3}{
  \node[draw=pine,fill=pine!9,rectangle,inner sep=2pt,rounded corners=1pt] at (\p) {$A_{\q}$};
}
\node[text=clay] at (10.7,3.15) {Branching vertex};
\draw[clay,thin] (10.55,2.85)--(10.1,2.19);
\end{tikzpicture}
\caption{Three selected fragments cost two factors of $C$. Each filled vertex has selected fragments in both children. At open vertices one child is integrated out. In the second moment, the three boxes can be the first coincident proposal indices on their branches.}
\label{fig:anti}
\end{figure}

\begin{theorem}[A pointwise particle bound]\label{thm:point}
Let $\cT_v$ contain $v$ and its descendants in the grouped tree. For every supported value $x$ in the corresponding block,
\begin{equation}\label{eq:bound}
 U_v(x)\le \prod_{A\in\cT_v}
              \left(1+\frac{C G_A(x_A)-1}{K}\right).
\end{equation}
At the root $\rho$, for every $x$ with $P(x)>0$,
\[
 Q(x)\ge\frac{P(x)}{U_\rho(x)},\qquad
 \max\{\TV(P,Q),\KL(P\|Q)\}\le
               \frac{|\cT|}{K}(C^B-1).
\]
\end{theorem}
\begin{proof}
Place independent flags of probability $1/K$ at all nodes in $\cT_v$. Along each descending branch stop at the first flag. The set $S$ of flags thus encountered is an antichain, possibly empty. Expanding \eqref{eq:pair} through its first term until a flag invokes its second term gives $F_v(x,y)$ as the expectation over flags of
\[
      \prod_{A\in S}
        \left[\frac{\ind_{\{x_A=y_A\}}}{P_A(x_A)}
               G_A(x_A)\prod_{i\in\ch(A)}U_i(x_i)\right].
\]
Averaging $y$ under $P_v$ and using \eqref{eq:antichain} bounds $U_v(x)$ by the corresponding expectation of
\[
      \prod_{A\in S}\left[C G_A(x_A)\prod_{i\in\ch(A)} U_i(x_i)\right]
\]
where the child product is taken separately at each $A$. We used $C^{|S|}$ to include the empty case. Inductively bound each child $U_i$ by \eqref{eq:bound}. These bounds are exactly the expected products of $C G_w(x_w)$ over all flagged descendants of $A$, independently of the first flags. After this substitution every flag contributes once. Taking expectation over independent flags proves \eqref{eq:bound}, including at leaves.

Write $\gamma=\gamma_\rho$ and $Z=Z_\rho$. Cauchy--Schwarz gives
\[
   P(x)^2=(\E\gamma(x))^2
      \le \E[\gamma(x)/Z]\cdot \E[\gamma(x)Z]
      \le Q(x) P(x)U_\rho(x),
\]
with $0/0$ set to zero. Returning a fallback on failure can only increase the mass used on this side of the inequality. This proves the pointwise bound. Each factor of \eqref{eq:bound} is at most $1+(C^B-1)/K$ by \eqref{eq:cap}. Taking logs bounds relative entropy. For TV sum only deficits, using $1-e^{-u}\le u$ for $u\ge0$. The same bounds apply if failure is represented by a separate outcome outside the word space.
\end{proof}

\begin{proof}[Depth upper bound using the particle rule, with the sharper query bound in Appendix~\ref{app:pool}]
Take $g=\max(1,\lfloor\log_2(\log_2 n/\log_2\log_2 n)\rfloor)$ for large $n$. Then $g\sim\log_2\log_2 n$, $B=o(\log n)$ and $C^B=n^{o(1)}$. The tree has at most $2n-1$ nodes. Take $K=\lceil(2n-1)(C^B-1)/\epsilon\rceil$. Apply Theorem~\ref{thm:point} and the query count in Section~\ref{sec:algorithm}.
\end{proof}

The proof also works for a growing $C$ whenever one can choose $g\sim\log_2\log_2 n$ with $2^g\log C=o(\log n)$. For example if $C$ is polylogarithmic in $n$, divide $\log_2 n$ by $(\log_2\log_2 n)^2$ before taking the outer logarithm in the choice of $g$.

\section{A lower bound for arbitrary randomized samplers}\label{sec:lower}

We use the affine support-search technique of Anari, Gao and Rubinstein \cite[Section 5]{anari}. Their hard instance uses a hidden partition with different constraint densities across blocks. Our instance uses a public tree. Each join adds one constraint. The proof must hide many of these constraints while keeping \eqref{eq:local} true at every split.

\subsection{A random hierarchy}

Take the largest integer $H$ such that $M=2^H$ satisfies $M(6H+6)\le n$. The $M$ intervals at depth $H$ in the prescribed binary tree will be called blocks. Each has at least $b=6H+6$ bits, and $H=\log_2 n-O(\log\log n)$. Keep only the vertices from the root down to and including these blocks, giving a complete tree of height $H$. Number its levels from the bottom, so blocks have level zero.

For each vertex $v$ in this tree independently choose a uniform binary vector $a_v$ of length $|v|$ and a fair bit $b_v$. Include the zero vector in the draw. Impose the equation
\begin{equation}\label{eq:hard}
                 \langle a_v,x_v\rangle=b_v
                   \quad\text{over }\F_2 .
\end{equation}
The target is uniform over simultaneous solutions. In the analysis of random draws only, define an arbitrary public default law if there is no solution. Later we restrict to a high-probability event where all rows have full joint rank.

\begin{lemma}[Local structure]\label{lem:good}
With probability $1-o(1)$ all coefficient rows are independent as linear forms, and each vertex marginal is uniform on the solutions inside that vertex. On this event, sibling ratios are at most two, sibling ranks at most two, and all prefix ranks at most $2M$.
\end{lemma}
\begin{proof}
Each block equation is nonconstant except with probability at most $2^{-b}$. For an internal vertex, condition on all descendant equations. In each of the two children with $s$ blocks there are at most $2s-1$ rows on at least $sb$ coordinates. The homogeneous nullspace in that child has dimension at least $sb-(2s-1)\ge b-1$. The parent row is nonconstant on both nullspaces except with conditional probability at most $2^{2-b}$. A union bound suffices.

On the stated event each new row is independent of all descendant rows and cuts the product of the two child solution sets in half. With either child fixed to a feasible word, exactly half of the other child's solutions pass. Thus uniform solutions at the parent give uniform child marginals. Induction from the root gives the claim simultaneously at every retained vertex. The density ratio at a join is twice the indicator that the left and right parities agree up to a fixed bit. The joint matrix is a sum of two nonnegative products. Inside a bottom block there is only one parity. In any split of a subinterval, marginalizing outside that interval either removes the condition or leaves one parity, giving the same bounds.

For a prefix cut, rows supported on just one side contribute only single-side factors. At most one crossing row per level remains. For each, specify the value of its left parity and impose the corresponding value on the right. Summing over these choices expresses the joint matrix as a sum of at most $2^{H+1}$ products.
\end{proof}

\subsection{What a batch of queries can reveal}
We give the algorithm access to exact masses of arbitrary subcube events $X_S=z_S$. This oracle implements binary masked queries by requesting the conditioning mass and the mass after fixing the desired bit to one in the same round. At a null context return, for example, a fair coin. The factor of two in the number of queries does not matter.

Suppose the algorithm has been shown all rows from the bottom through some level, possibly none. It fixes a query independently of the remaining rows given this information. A simulator reveals the next $g$ levels to itself, or all that remain if fewer. It computes the mass under the uniform distribution using only the rows revealed so far, using the public default on an empty solution set. The following lemma quantifies when this gives the full answer. In its use $g$ will depend on the query exponent.

\begin{lemma}[One phase]\label{lem:phase}
Put $m=2^g$. Except with probability at most
\[
             4M\big(e^{-m/128}+2^{-m}\big)
\]
over the still unknown rows, the truncated and full masses agree for a fixed query, conditional on any already revealed equations.
\end{lemma}

\begin{proof}
If there are no rows above the new truncation the assertion is automatic. Otherwise consider a vertex $v$ above it. Within $v$ the lowest previously unknown level contains $m'\ge m$ disjoint intervals. Intersect the old constraints in each of these intervals with the query assignment there. If a local intersection is empty the restricted count is already zero. Otherwise let $t_i$ be the dimensions of the resulting affine spaces.

If at least $m'/2$ of them have dimension at most five, the new equation on each such interval is inconsistent with its local space with probability $2^{-t_i-1}\ge1/64$. Indeed it must be constant there and its right-hand side must disagree. These tests are independent conditional on the past. With probability at least $1-e^{-m'/128}$ the query is impossible already after the first new level, which the simulator sees.

Otherwise the total remaining dimension in $v$ before the new rows is at least $3m'$. All strict descendants at previously unknown levels together add $2m'-2$ equations. Process rows from the bottom up. If the restricted local system is still feasible just before the equation at $v$, its dimension is at least $m'$. The independent coefficient at $v$ is nonconstant on this space except with probability at most $2^{-m'}$. A nonconstant row halves the local count exactly.

Apply these estimates at all vertices above the truncation and repeat for the empty query to control the denominator. There are fewer than $2M$ vertices, so a union bound gives the stated probability. The tree intervals are laminar. After processing each complete level from the bottom, every equation used so far lies inside one of the disjoint intervals at that level. The solution set for the processed equations therefore factors over those intervals, both with and without the query assignment imposed. Outside the exceptional event every new row halves its local count whenever positive. If the total count at truncation is positive, the $k$ remaining rows multiply it by $2^{-k}$. The restricted count has the same multiplier, with zero remaining zero. The requested mass ratio is unchanged. If the total count at truncation vanishes, both systems are inconsistent and use the default.
\end{proof}

\begin{proof}[Lower bounds of Theorem~\ref{thm:sharp}]
Fix $a,\eta$ and choose
$g=\lceil\log_2(c_a\log n)\rceil$ with $c_a=512(a+4)$.
Run the sampler with a simulated transcript. In round $j$ the simulator answers all queries with the rows on the first $jg$ levels counting from the bottom, truncating at the root. The sampler's random tape is shared with a true run. In the simulation the list for each round is a function only of that tape and previously revealed rows. Lemma~\ref{lem:phase} applies to every member of that list conditional on the past. A union bound over queries and rounds shows the transcripts agree with probability $1-o(1)$. This argument never conditions on the event that the earlier simulated answers were correct.

After $t\le(1-\eta)d_n$ rounds we have $tg\le(1-\eta/2)H$ for sufficiently large $n$. The simulated output is independent of all equations above the truncation. It satisfies those equations with probability $2^{-k}$ where $k$ is the number of unrevealed vertices, which tends to infinity. Thus the average probability of satisfying every equation in the true experiment is $o(1)$. Restricting the random construction to the good event in the proof of Lemma~\ref{lem:good} changes this by $o(1)$. Some valid instance has success probability $o(1)$. Measuring TV on its support proves the second assertion.

For the last assertion take $P^+=(2P+U)/3$ with $U$ uniform on all words. Its subcube masses are available from those of $P$ at no extra round cost. Its ranks increase by at most one. At a split,
\[
 P_v^+\le \tfrac43 P_aP_b+\tfrac13 U_aU_b
              \le 3 P_a^+P_b^+.
\]
The algorithm still finds the original support with probability $o(1)$ on some instance, while $P^+$ gives it mass at least $2/3$. This proves the lower bound for strictly positive laws.
\end{proof}

\section{Nearly linear query complexity by recombining accepted words}\label{sec:groups}

Can the hard family itself be sampled at the optimal depth with far fewer queries? A different use of the tokens is possible here. A few accepted fragments can describe a collection of valid assignments much larger than the list itself. We need to represent only the distinctions that later merges can observe.

Let $G$ be a fixed finite group with known multiplication, order $q>1$ and minimum index $k$ of a proper subgroup. The target $P$ is uniform on a left coset $x^0 H$ of an unknown subgroup $H\le G^n$. No generators, defining constraints, or feasible word are given. In particular the sampler may use the group law on the alphabet, but has to discover compatibility from the masked oracle. In the binary case the operation is exclusive or and the support is an unknown affine subspace. All the hard laws from the second part of Theorem~\ref{thm:sharp} belong to this class.

\begin{theorem}[Sampling hidden cosets]\label{thm:group}
Assume \eqref{eq:local} for a constant $C\ge2$. For any $0<\epsilon<1/2$, a sampler using only masked predictions and operations in $G$ fails with probability at most $\epsilon$. Conditional on success its output is exactly uniform on $x^0 H$. It uses at most
\[
  1+\lceil h/g\rceil\text{ rounds},\qquad
  O\big(n\lceil h/g\rceil C^{2^g-1}((h+2^g)\log C+\log(n/\epsilon))\big)
\]
single-token queries for $1\le g\le h$. Here $h$ is the height of the binary tree. For fixed error on the balanced tree this gives $n^{1+o(1)}$ queries and $(1+o(1))d_n$ rounds.

The same guarantee holds if the oracle predicts $P^+=(1-\alpha)P+\alpha U$, where $U$ is uniform on $G^n$ and $0\le\alpha<1$ is known, and each reported token probability has absolute error strictly below $\Delta=(1-\alpha)(k-1)/(2q)$ on contexts feasible under $P$. To sample $P^+$, after a successful run replace the result by a fresh uniform word with probability $\alpha$.
\end{theorem}

\subsection{What the rest of the word can see}
Write $H_A$ for the projection of the subgroup onto coordinates $A$, and
\[
       K_A=\{z_A:(z_A,1_{A^c})\in H\}.
\]
Here $1$ is the group identity and the notation specifies the coordinates, irrespective of their order. Conjugation by lifts of elements of $H_A$ shows $K_A$ is normal in $H_A$. For a feasible fragment $u$ define its class to be the image of $(x_A^0)^{-1}u$ in $H_A/K_A$. This definition is used only in the analysis. Two fragments of the same class have the same feasible completions. The quotient is the usual state space across a cut of a group code \cite{forney}.

\begin{lemma}[Number of classes]\label{lem:classes}
At binary depth $j$ the number of classes is at most $C^j$. For any partition of a grouped node $A$ into its children, feasibility of a tuple and, when feasible, its class at $A$ depend only on the child classes. Under independent uniform child classes the probability of feasibility is at least $C^{1-B}$, and the conditional class at $A$ is uniform.
\end{lemma}
\begin{proof}
At a binary join $v$ with children $a,b$, the ratio on supported pairs is
$[H_a\times H_b:H_v]\le C$
because projections of uniform cosets are uniform. The product $K_a\times K_b$ is contained in $K_v$. Moreover $K_v$ projected onto $H_b$ might be smaller than $H_b$, but the kernel of that projection is exactly $K_a$ embedded on the first coordinates. Thus
\[
      |H_a|/|K_a|\le |H_a|\,|H_b|/|K_v|
               \le C\,|H_v|/|K_v|.
\]
The same holds for $b$ and the root has one class. Iterating the inclusion of the products of child kernels shows that right multiplication by any combination of their elements preserves both parent feasibility and its class. Independent uniform classes can therefore be analyzed by drawing independent uniform lifts. Conditioning these on feasibility gives the uniform parent marginal. The probability of acceptance is the reciprocal of the grouped index, at least $C^{1-B}$ by \eqref{eq:cap}.
\end{proof}

\subsection{Random recombination}

Store $L+1$ accepted fragments $u_0,\ldots,u_L$ at a node. To propose a new fragment take fresh independent fair bits $b_i$ and form
\begin{equation}\label{eq:prod}
      u_0\,(u_0^{-1}u_1)^{b_1}\cdots(u_0^{-1}u_L)^{b_L}.
\end{equation}
All operations are coordinatewise and the order is fixed. In a binary affine space this is a uniform draw from the affine hull of the list, allowing arbitrary linear dependencies. For a noncommutative group the order of the factors matters. A key property is equivariance under common left translation. The differences remain unchanged and the returned fragment translates with the list.

\begin{lemma}[Class distribution after recombination]\label{lem:subprod}
Suppose the stored classes are iid uniform on a quotient of size $m$. Let $\pi$ be the conditional distribution of the returned class given the list. Then
\[
       \E\TV(\pi,\mathrm{Unif})\le\frac12\sqrt{(m-1)2^{-L}}.
\]
\end{lemma}
\begin{proof}
On classes the output is the base class multiplied by an ordered subproduct of $L$ independent uniform differences. The differences are independent of the base. For two distinct masks of bits choose an index used in only one. Condition on the base and all other differences. Exactly one value of the remaining difference makes the products equal. Thus the expected collision probability of two draws conditional on the list is
$2^{-L}+(1-2^{-L})/m$.
Subtract $1/m$ and apply Cauchy--Schwarz to the difference of the two mass functions. This is the classical random-subproduct estimate \cite{erdos,pak}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:group}]
A feasibility test is available for any candidate on any interval in one batch. On a prefix feasible under $P$, the next coordinate is uniform on a coset of a subgroup of $G$, since the fiber over that prefix is uniform on a coset. The feasible prefix itself has probability at least its uniform-word mass under $P$. Hence under $P^+$ the posterior weight of the clean component is at least $1-\alpha$. If all symbols are feasible the true prediction is exactly uniform. Otherwise at most $q/k$ are feasible, each with probability under $P^+$ at least
\[
            1/q+(1-\alpha)(k-1)/q=1/q+2\Delta .
\]
Impossible tokens have probability at most $\alpha/q$. Take the set of entries whose reported probability exceeds $1/q+\Delta$. If that set is empty, declare all symbols possible. Otherwise declare precisely that set possible. The strict error bound makes this exact at every clean-feasible prefix. Apply this rule along each candidate's chain. A candidate outside the support is rejected at its first impossible token regardless of later replies.

Use the grouped tree in Section~\ref{sec:algorithm}. Put
\[
 R_0=(h+B)\log_2 C+\log_2(16n/\epsilon),\quad
 L=\lceil 16 R_0\rceil,\qquad
 K=\lceil 4C^{B-1}(L+1)\rceil .
\]
At leaves determine all possible symbols with one unary query per position and sample $L+1$ of them iid uniformly. At every internal node, form $K$ independent proposals conditional on the lists, each using an independent recombination \eqref{eq:prod} per child. Test them in a single round. Retain the first $L+1$ successes, allowing repeats, or declare failure on a shortage. On success return a recombination at the root. Stored words are feasible throughout, since each recombination stays in the same projected coset. The query count follows immediately.

To bound failure, compare with an ideal experiment on classes only. Propose independent fresh uniform child classes on every use, and use the same acceptance and retention rules. By Lemma~\ref{lem:classes}, each nonleaf has at least $4(L+1)$ expected hits, conditional on successful descendants. A binomial lower-tail bound gives shortage probability at most $e^{-(L+1)}$ there. Conditional on enough hits the retained classes are iid uniform, because acceptance indicators can be revealed before the accepted class values. The ideal experiment forgets the old lists when generating new proposals.

While class lists agree couple each required class draw maximally. The conditional error in one such draw is a function only of the child class list. When bounding the probability of the first mismatch, drop the indicator of prior agreement and integrate this nonnegative error over the ideal list. This avoids assuming that a list remains uniform conditional on coupling success. There are fewer than $2nK$ child draws. By Lemma~\ref{lem:subprod} and the size bound, total failure probability is at most
\[
      2n e^{-(L+1)}+nK\sqrt{C^h\,2^{-L}}\le\epsilon .
\]
For the last inequality $2n\le 2^{R_0}$, $K\le 2^{3R_0}$ and $C^h\le2^{R_0}$ suffice.

Finally, the subgroup $x^0H(x^0)^{-1}$ acts transitively by left translation on the feasible words. Its projections preserve all local feasibility tests. Translate the leaf draws by any such element and use the same random masks at all higher vertices. The retained lists and returned word translate, and success is unchanged. The leaf laws are invariant. Hence, conditional on success, the output distribution is invariant under a transitive group and is uniform on the entire coset. This exact symmetry statement does not depend on the approximation in Lemma~\ref{lem:subprod}. That approximation was needed only for the probability of success.
\end{proof}

For the hard binary hierarchy the allowable error per predicted probability is strictly below $1/4$. For the positive mixture of Theorem~\ref{thm:sharp} it is strictly below $1/6$. The sampler need not know the defining equations, the quotient maps, or the dimensions. It knows the group law. The exact oracle is included in each predictor class. The lower bound for fixed TV error in $(0,1)$ for the clean hierarchy and in $(0,2/3)$ for the positive mixture therefore applies to these uniform guarantees. At TV tolerance $2/3$, returning the uniform law already suffices for this mixture. Thus the leading depth is sharp even with a width cap $n^a$ for any fixed $a>1$ on these binary classes. No such lower bound is asserted for every alphabet group. If $C$ is smaller than the smallest prime dividing $|G|$, each join index must be one and the law factorizes.

\subsection{The exact accuracy needed to identify the law}\label{sec:threshold}

At equality in the prediction-error bound the conclusion changes. Even a predictor consistent with one joint distribution can hide the target. This is an information obstruction. There is no constraint on computation, number of rounds or number of queries in the next result.

\begin{proposition}[Accuracy threshold]\label{prop:threshold}
Let $q=|G|>1$ and $k$ be the least index of a proper subgroup of $G$. Let $0\le\alpha<1$ be known and put
\[
                \Delta=\frac{(1-\alpha)(k-1)}{2q}.
\]
If absolute prediction errors up to and including $\Delta$ are allowed, every sampler has worst-case TV error at least
\[
                 (1-\alpha)(1-1/k)-o(1)
\]
for sampling $P^+$ as $n$ grows. This already holds on product laws and when errors are bounded at every context of positive $P^+$ mass. For $\alpha=0$ the worst-case error tends to one. In the clean binary case the latter conclusion holds even with all one-site marginals known to be fair, sibling ratios at most two and prefix ranks at most two.
\end{proposition}
\begin{proof}
Choose a subgroup $J$ of index $k$. Let $u$ and $v$ be the uniform laws on $G$ and $J$ respectively. In instance $j$ restrict only coordinate $j$ to $J$. Its contaminated law has independent coordinates with marginal $w=(1-\alpha)v+\alpha u$ there and $u$ elsewhere. Give the same prediction $(u+w)/2$ at every position in every context. Its coordinatewise error is at most $\Delta$ since $\|u-w\|_\infty=(1-\alpha)(k-1)/q$. The output law $Q$ is independent of $j$.

Write $T$ for the event that at most a fraction $1/k+n^{-1/4}$ of the symbols lie in $J$. This has probability $1-o(1)$ under every instance by concentration of the other coordinates. For $E_j=T\cap\{x_j\in J\}$, the instance-$j$ probability is at least $1-\alpha+\alpha/k-o(1)$. Yet the average $Q(E_j)$ over $j$ is at most $1/k+n^{-1/4}$. This proves the first claim. In this particular subfamily the uniform output attains the stated leading error.

When $\alpha=0$ restrict each coordinate independently to $J$ with probability $1/2$, otherwise leaving it free. The same predictor works for all restrictions. A target draw lies outside $J$ at a binomial number of coordinates with mean $n(1-1/k)/2$, averaging over the construction. It always satisfies all restrictions. A fixed word with at least $t=n(1-1/k)/4$ coordinates outside $J$ satisfies all restrictions with probability at most $2^{-t}$. For each instance take the event of satisfying the restrictions and having at least $t$ such coordinates. The average target probability tends to one, while the average under any common output law is at most $2^{-t}$.

For fair bits split the coordinates into $m=\lfloor n/2\rfloor$ independent consecutive pairs and possibly one independent fair bit. Independently choose each pair to be a shared fair bit or two independent fair bits with equal probability. Give a fair prediction when the partner is unseen and assign probability $3/4$ to copying it otherwise. This oracle itself is consistent with a product of correlated pairs. Its error is at most $1/4$. These affine laws obey the stated bounds, since any prefix cuts at most one pair and any binary interval join splits at most one pair. Apply the preceding argument to unequal pairs, with threshold $m/8$. Under the random choice of target and word, the count has distribution $\Bin(m,1/4)$, while a word with at least $m/8$ unequal pairs is compatible with probability at most $2^{-m/8}$.
\end{proof}

For $m$ fair pairs the proof gives, for any integer $1\le t\le m$, the finite lower bound
\[
                \Pp\{\Bin(m,1/4)\ge t\}-2^{-t}.
\]
At $n=128$ and $t=8$ this exceeds $0.9917$. At $n=512$ and $t=28$ it exceeds $1-9\cdot10^{-9}$. Both follow by summing the binomial tail with denominator $4^m$. These are worst-case bounds over possible targets at the same predictor.

Together with Theorem~\ref{thm:group} this gives the exact threshold for uniformly vanishing TV error. The hypothesis bounds the absolute error on each probability. A small training loss averaged over masks need not control this maximum. In the fair binary example the value at equality is decisive even if all possible masks can be queried.

\section{Errors on genuine contexts}\label{sec:robust}

Suppose the prediction vectors are fixed but may be mutually inconsistent. In the weighted algorithm use the chain of these predictions to define a normalized law $q_A$ separately on every node in the grouped tree. It is normalized by summing the product from the last token backwards. Define
\[
 \epsilon_A=\TV(q_A,P_A),\qquad
 \widehat G_A(x)=\min\left\{D,\frac{q_A(x)}{\prod_i q_i(x_i)}\right\}
\]
for internal nodes, with any value in $[0,D]$ on zero denominators. Use $q$ at the leaves. Score proposed tuples by $\widehat G$. For this section always continue on zero total weight using uniform indices, even at the root. The exact algorithm agrees with the earlier rule on success and we retain the convention $Z=0$ after failure.

\begin{proposition}[Approximate masked predictions]\label{prop:rob}
For internal nodes let $\eta_A$ denote the mean absolute error of $\widehat G_A$ under the product of the true child marginals. With $Q_{\rm app}$ the resulting output law,
\begin{align*}
 \eta_A&\le 2\epsilon_A+2D\sum_{i\in\ch(A)}\epsilon_i,\\
 \TV(P,Q_{\rm app})&\le \frac{|\cT|}{K}(C^B-1)
   +2K\left(\sum_{\rm leaves}\epsilon_i+D\sum_{\rm internal}\eta_A\right).
\end{align*}
Each $\epsilon_A$ is bounded by the square root of half the sum of the single-token excess log losses along that node's chain, evaluated on contexts under $P$.
\end{proposition}
\begin{proof}
At a fixed tuple let $p,q$ be the target and predicted parent masses, and $u,v$ the products of child masses. Write $r=\widehat G_A$ there. We have $p=\min(p,Du)$ and $rv=\min(q,Dv)$. The function $t\mapsto\min(q,Dt)-rt$ is $D$-Lipschitz and vanishes at $v$. Thus $|p-ru|\le|p-q|+D|u-v|$. Sum over tuples and use product coupling. The log-loss statement follows by the chain rule and Pinsker.

Couple exact and predicted transcripts. At leaves couple each incoming pair maximally. At every later choice, compare the true and predicted weights on the \emph{same exact proposal list}. Generate a hypothetical maximal coupling for this choice using fresh randomness. Use it in the predicted run whenever its incoming lists are the same. If they differ, use a separate draw from the predicted rule. In this way all exact and hypothetical choices can be generated even after a discrepancy. Absence of every local discrepancy implies identical final words.

Tilt the joint probability measure on transcripts by the nonnegative density $Z=Z_\rho$, which has mean one. Denote the tilted measure by $\Pp_*$. Under $\Pp_*$ the exact selected word has law $P$ by Lemma~\ref{lem:second}. The conditional expectation of $Z$ given the exact subtree at $A$ and all hypothetical choices made inside that subtree (excluding draws at its parent) equals $Z_A$. Indeed one can average out siblings and parents successively. For one parent, the independent sibling first moments are their true marginals and summing the exact parent ratio over these marginals gives one on the child's support. When $Z_A=0$ the identity is automatic. The extra coupling randomness contains no information about the other exact subtrees.

Let $w_A,\widehat w_A$ be the normalized index weights on the exact proposals in an internal node. Then
\begin{equation}\label{eq:discrep}
          \E[Z_A\TV(w_A,\widehat w_A)]\le\eta_A .
\end{equation}
Indeed multiplying the TV by the true average weight bounds it by the empirical mean absolute error of the scores. This follows by adding and subtracting the predicted weights with true normalization and still holds at zero predicted mass. Multiply by the product of the child $Z_i$. Average first over proposals and then use independent child first moments.

By the tilt identity the leaf mismatches cost at most $K\sum_{\rm leaves}\epsilon_i$. For selecting $K$ tuples at a parent use $Z_A\le D\prod_{i\in\ch(A)} Z_i$. Conditional on complete child-subtree histories, the union bound for a mismatch costs at most $K$ times the sum of their index-weight TVs, zero at unit-weight leaves. Thus by \eqref{eq:discrep} and child independence the tilted contribution is at most $KD$ times the sum of internal child errors $\eta_i$. The final draw costs at most $\eta_\rho$. The probability of any discrepancy under $\Pp_*$ is bounded by $b=K(\sum_{\rm leaves}\epsilon_i+D\sum_{\rm internal}\eta_A)$.

For $P(x)>0$ let $e(x)$ be the conditional tilted probability of a discrepancy given exact output $x$. Apply Cauchy--Schwarz on histories with exact output $x$ and no discrepancy. Their tilted mass is $P(x)(1-e(x))$. The unweighted probability is at most $Q_{\rm app}(x)$. The second moment of $Z$ on these histories is at most $\E[Z\gamma_\rho(x)]=P(x)U_\rho(x)$. Hence
\[
       Q_{\rm app}(x)\ge
           P(x)\frac{(1-e(x))^2}{U_\rho(x)}.
\]
Using the uniform upper bound from Theorem~\ref{thm:point}, $1-(1-z)^2\le2z$ on $[0,1]$, and $\E_P e\le b$ proves the result.
\end{proof}

The error bound can be large. It prices a disagreement anywhere in the computation, including discarded proposals. Its purpose is to obtain a sufficient condition using only errors on real data, despite the algorithm's many hypothetical contexts. The predicted law of a node is computed afresh by the chain rule, never by recursively multiplying clipped weights.

\section{Low prefix rank without a ratio cap}\label{sec:rank}

We now change both the assumption and the sampler. Use the original binary interval tree, with no grouping. Remove \eqref{eq:local}. For each node $A$ let $\Hist_A$ be the entire prefix ending immediately before $A$. For $P_A(z)>0$ put
\[
 s_A(z)=\max_{h:P(\Hist_A=h)>0}
       \frac{P(X_A=z\mid\Hist_A=h)}{P_A(z)},\qquad
 L_A=\E_{P_A}s_A.
\]
Here $s_A\ge1$, with $s_A=1$ for the empty prefix. The quantity $\log L_A$ is maximal leakage \cite{issa}. Write $r_A$ for the ordinary rank of $[P(\Hist_A=h,X_A=z)]_{h,z}$. We have $L_A\le r_A$. To see this, take the stochastic matrix from prefixes to $z$ on supported rows, and compose it with a deterministic map sending each $z$ to a maximizing prefix. The trace of the resulting stochastic matrix is $L_A$. Each eigenvalue has modulus at most one and the rank is at most $r_A$. This is also an instance of bounds on column maxima \cite{lavi}. Marginalization gives $r_A\le r$ under prefix rank $r$.

\paragraph{Full-product algorithm.}
Generate $K$ iid particles at each leaf, independently between leaves. For a binary join of children $a,b$, form all $K^2$ pairs, weighting pair $(i,j)$ by
\[
       G_A(x_i,y_j)=\frac{P_A(x_i,y_j)}{P_a(x_i)P_b(y_j)}.
\]
Draw $K$ pairs independently from this weighted list with replacement. The resulting pool has equal weights. Return one uniform root particle. A zero denominator in normalizing the list leads to a fixed fallback. As before we can draw just once at the root. This uses at most $n+nhK^2$ single-token queries and $h+1$ rounds at height $h$. The ratio is computable by a conditional chain on the right child divided by its stored probability. This full-product resampling is also used in particle smoothing \cite{dsmc,kuntz}.

\begin{theorem}[Rank and sample budget]\label{thm:prefix}
For the full-product algorithm, writing $\rho$ for the root, we have
\begin{align*}
 Q(x)&\ge P(x)\prod_{A\ne\rho}
                  \left(1+\frac{s_A(x_A)-1}{K}\right)^{-1},\\
 \max\{\TV(P,Q),\KL(P\|Q)\}
     &\le\frac1K\sum_{A\ne\rho}(L_A-1)
       \le\frac{(2n-2)(r-1)}K
\end{align*}
at every supported word in the first line and under prefix rank at most $r$ for the last inequality. No lower bound on individual positive probabilities is required.
\end{theorem}
\begin{proof}
Use $Z_A$ equal to the product of child normalizers times the average of the $K^2$ pair weights. Now $\gamma_A$ is $Z_A$ times the equally weighted empirical law \emph{after} resampling. Let $\nu_A=G_A(\gamma_a\otimes\gamma_b)$ be the unnormalized measure before resampling, with mass $Z_A$. At a leaf use $\nu_A=P_A$. Failure again sets the masses to zero. Conditional expectation of $\gamma_A$ given the complete child-subtree histories is $\nu_A$, so induction gives $\E\gamma_A=P_A$.

Define $F_A,U_A$ as in Lemma~\ref{lem:second}, using these new measures. Set $J_A(x,y)=F_a(x_a,y_a)F_b(x_b,y_b)$, with $J_A=1$ at leaves. The recurrence is now
\begin{equation}\label{eq:full}
 F_A(x,y)=(1-1/K)J_A(x,y)
        +\frac{\ind_{\{x=y\}}}{KP_A(x)}
                 \sum_z P_A(z)J_A(x,z).
\end{equation}
In fact the coincident-index contribution before division is
$K^{-1}\ind_{\{x=y\}}\E[\nu_A(x)Z_A]$.
Expand $Z_A=\sum_z\nu_A(z)$ to obtain the formula. The retained factor of $Z_A$ matters. Deleting it would ignore the dependence created by previous resampling.

Fix $x$. We prove by induction that for every supported prefix $h_0$,
\[
 \E[F_A(x,Y_A)\mid\Hist_A=h_0]
      \le \prod_{w\in\cT_A}
          \left(1+\frac{s_w(x_w)-1}{K}\right),
             \qquad Y\sim P,
\]
where $\Hist_A$ here is taken from $Y$ and $\cT_A$ is the ungrouped subtree. First average $J_A$ conditionally. Given $h_0$ and the entire left fragment, the history for the right child is fixed. Apply the right bound and then the left one. This costs exactly the product for proper descendants. Averaging over $h_0$ also bounds the unconditional sum in \eqref{eq:full} by that product. The diagonal coefficient costs at most $s_A(x)/K$ upon conditional averaging. Adding the distinct-index term completes the induction, including at leaves. At the root $s_\rho=1$. The Cauchy--Schwarz argument of Theorem~\ref{thm:point} gives the first inequality of the theorem. Write $V(x)$ for the product before reciprocation. Since $s_A\ge1$ pointwise, $V(x)\ge1$ and
\[
 (P(x)-Q(x))_+\le P(x)(1-V(x)^{-1})\le P(x)\log V(x).
\]
Summing the positive deficits bounds TV directly. Taking logs of the same pointwise bound controls forward KL. Both are at most $\E_P\log V(X)\le K^{-1}\sum_{A\ne\rho}(L_A-1)$ by $\log(1+z)\le z$.
\end{proof}

Taking $K=\max(1,\lceil (2n-2)(r-1)/\epsilon\rceil)$ suffices. This gives $O(n^3r^2\log n/\epsilon^2)$ queries on the balanced tree. A sibling ratio compares fragments after all exterior positions are marginalized. Prefix rank controls the matrix between a fragment and its entire past. A rare copied symbol has small prefix rank despite an arbitrarily large sibling ratio. Conversely, mix the independent uniform law on two $m$-valued halves and the uniform diagonal law with weights $1-1/m$ and $1/m$. Each marginal is uniform, the largest ratio is $2-1/m$, and the matrix has rank $m$ because it is a positive multiple of the identity plus a positive semidefinite matrix. For $m$ a power of two, write each half in bits. Every lower split has ratio one. Neither structural restriction implies the other uniformly in length.

\subsection{What independent leaves can cost}
The next lower bounds concern any rule that must output one of the $K$ sampled tokens at each position, with independent iid marginal lists at all positions. The algorithm may inspect the true law. These restrictions are stronger than the oracle model of Theorem~\ref{thm:sharp}. Use an alphabet of size at least $r$. Either forbid fallbacks or fix a single fallback word before the choice of the law. In the latter case we make its symbols common by position-specific relabeling and interpret the events in the proof after undoing these permutations.

\begin{proposition}[Independent leaf lists]\label{prop:budget}
For $2\le r\le K$ there is a law of prefix rank at most $r$ for which every such rule has
\[
      \KL(P\|Q)\ \ge\
       \frac{r-1}{2K}\left(n\log 2-\log(2K)-1\right).
\]
For $b=\lceil\log_2(8K)\rceil$ there is also a law of prefix rank at most $r$ for which
\[
        \TV(P,Q)\ \ge\ c\min\{1,\lfloor n/b\rfloor(r-1)/K\}
\]
with an absolute $c>0$.
\end{proposition}
\begin{proof}
Draw one symbol with $r-1$ rare values of probability $1/(2K)$ each, and repeat it at every position. All remaining mass belongs to the common symbol. To output a particular constant rare word requires that symbol in every list, with probability at most $2^{-n}$ by a union bound at each position and independence. The union event over rare words has target mass $p=(r-1)/(2K)$ and output mass $q\le(r-1)2^{-n}$. Binary data processing gives divergence at least $p\log(p/q)-p$, proving the claim.

For TV use independent copies of this construction in disjoint consecutive blocks of length $b$ and pad deterministically. Each prefix cuts at most one block. Take the event that at least one of the first $m=\min(\lfloor n/b\rfloor,\lfloor K/(r-1)\rfloor)$ blocks is a constant rare word. If $m=0$ the bound is trivial. Otherwise the target mass is $1-(1-p)^m\ge mp/2$ since $mp\le1/2$. The output mass is at most $m(r-1)2^{-b}\le mp/4$. This proves the result, for example with $c=1/16$.
\end{proof}

\section{Numerical checks and failure modes}\label{sec:experiments}

The algorithms in this paper spend different amounts of computation per merge. We test the mathematical claims on specified finite models. No language model was fitted. Unless otherwise stated a failure is recorded as its own output symbol, which gives an upper bound on TV for any fallback. We evaluate the distribution after averaging over all algorithm randomness.

\subsection{Exact checks of grouped importance sampling}

We enumerated every ordered proposal tuple for 11 four-bit laws, two tree shapes and $K=2,3$. The two shapes were binary joins and a single four-child join. These 44 cases used exact rational probabilities and fallback $0000$. At a child with normalized empirical measure $\widehat P$, the quantities sent to the enumerator at the parent for an ordered tuple $t$ were
\[
     \E\left[\ind_{\rm success} Z^j \prod_{i=1}^K\widehat P(t_i)\right],
                    \qquad j=0,1,2.
\]
Child entries with the same $j$ multiply. This computes the output law and two unnormalized moments independently of the formula for $F$. The checks covered 12,672 second moments, 952 pointwise bounds, 2,666 antichain inequalities, and 6,952 token chains including 2,024 impossible assignments with ordering counted. Every equality and inequality checked held.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Target & $K$ & Binary TV & Four-way TV\\
\midrule
Independent bits & 3 & 0 & 0\\
Even parity & 3 & 0.16384 & 0.11343\\
Uniform on $0011,1100$ & 3 & 0.58298 & 0.69560\\
Same two words with $1/3$ uniform noise & 2 & 0.48926 & 0.50781\\
\bottomrule
\end{tabular}
\end{center}
Both the parity and two-word examples have $C=2$. Grouping helped the first and hurt the second. Positive weights in the smoothed example prevented extinction but allowed considerable bias.

\subsection{Does recombination prevent failure?}\label{sec:recombine}

We used three binary affine families with $C=2$ and fair one-token marginals. In the first all bits agree. In the second, consecutive four-bit blocks have an unknown common parity. Each block has three independent free bits given that parity, so the support has size $2^{1+3n/4}$. In the third we generated public-tree instances of Section~\ref{sec:lower}, rounding bottom block sizes to powers of two and checking both child restrictions of each equation. These families test the propagation of constraints. Dedicated algorithms given the explicit equations could solve them directly.

In these power-of-two simulations any shorter group of levels sits at the root. The proofs need only the bounds on the grouped height and the number of levels merged at once. Compare three methods with $K$ proposals per grouped join. \emph{Span} retains the first $m=L+1$ feasible proposals and draws fresh affine combinations. \emph{List} retains the same number and resamples its entries. Both fail if fewer than $m$ pass. \emph{All} keeps every hit and resamples from that list, requiring only one hit. Uniform affine targets give equal positive weights at each join. In the matched comparison all three procedures draw directly from the exact leaf marginals, available from their single-site queries. This removes one source of extra variability. In particular the span method can use fresh leaf draws without first storing leaf representatives. This only removes leaf errors in the proof of Theorem~\ref{thm:group}. By the same symmetry each method is uniform conditional on success. Its TV with a failure symbol is exactly its failure probability.

\begin{table}[ht]
\centering\small
\caption{Failure counts for the common-parity law, with $m=16$. All and Span use 1,024 trials per method. The list column uses 1,024 trials for the first two settings and 512 for the rest. Entries are failures divided by trials.}\label{tab:parity}
\medskip
\begin{tabular}{rrrrrr}
\toprule
$n$ & $g$ & $K$ & List & All & Span\\
\midrule
128 & 1 & 96 & 513/1024 & 0/1024 & 0/1024\\
512 & 1 & 96 & 1001/1024 & 49/1024 & 0/1024\\
2048 & 1 & 96 & 512/512 & 629/1024 & 0/1024\\
512 & 2 & 96 & 512/512 & 408/1024 & 1024/1024\\
512 & 2 & 384 & 447/512 & 0/1024 & 0/1024\\
\bottomrule
\end{tabular}
\end{table}

At $n=2048$ in Table~\ref{tab:parity} the cap is 12 rounds and 2,164,736 single-site queries per sample. The 95\% Wilson intervals for the All and Span failure probabilities are approximately $[0.584,0.644]$ and $[0,0.00374]$. The upper confidence limit remains positive when no failure is observed. At fixed $K=96$, grouping one more level at $n=512$ reversed the result. A node needing several simultaneous agreements can fail to collect enough hits. The larger $K$ comparison varies the query cost.

On the all-equal law at $n=512$, $g=1$, $K=96$, $m=16$, Span had 0 failures in 2,048 trials against 799 for All with direct leaf draws. The random hierarchy showed no blanket advantage. At $n=4096$, $g=2$, $K=128$ and $m=8$, Span failed 34 times across four systems and 256 total trials. A weighted baseline keeping every hit with empirical size-$K$ leaf lists had zero observed failures. The faster rate proved for recombination concerns a worst-case guarantee. The algorithm can waste information by discarding hits.

\paragraph{How the simulations access predictions.}
The large tests exploit the structure of the law to simulate the decision at each join. A word's contributions to equations at larger intervals suffice for later tests. The simulator combines these bits by exclusive or, and integrates out unused draws at unconstrained levels. It uses no equations to choose proposals. These are simulations of a masked algorithm, with a query cap computed from the proposed words. They do not measure the latency of neural calls.

\paragraph{Exact failure recursion.}
For the common-parity experiment propagate the law of the probability of proposing parity one, with total mass equal to the chance of being live. For List this probability is the fraction of ones among the $m$ stored parities. For Span it is 0 or 1 for a constant list and $1/2$ otherwise. Above the four-bit level, given child probabilities $p_i$, the two accepted-label probabilities are $u=\prod_i p_i$ and $v=\prod_i(1-p_i)$. A list is live if at least $m$ of $K$ proposals pass. Conditional on this and the child probabilities, the number of ones in the first $m$ accepted labels has law $\operatorname{Bin}(m,u/(u+v))$. At $u+v=0$ the live mass vanishes. The supplement gives the initialization for the direct-leaf version and the recurrence. For $g=1$, $K=96$ and $m=16$ it gives Span failure $0.00023593$ at $n=2048$ and List failure $0.98517225$ at $n=512$. In $1{,}024$ iid runs the probability of at most the observed $1{,}001$ List failures is about $0.0355$. This comparison is one of several. The exact probabilities and the simulation frequencies answer different questions.

In a direct check at $n=2048$ the sampler used all 2,164,736 predictions with errors up to $0.249$. The resulting word passed all 511 parity checks. This single run verifies an implementation. The failure estimates in Table~\ref{tab:parity} come from the projected simulations.

A separate implementation submitted all the individual queries to a tabulated oracle on a binary affine example and on a translated diagonal subgroup of $S_3^4$, where $S_3$ is the noncommutative permutation group on three objects. This implementation stored iid leaf lists. For both $\alpha=0$ and $1/3$ we compared exact predictions with probability errors set to 99\% of the threshold in Theorem~\ref{thm:group}. All 8,192 paired runs agreed in the returned clean word or failure. The same random seeds were used across noise settings. At the smaller budgets there were 447 failures in 1,024 binary runs and 122 in 2,048 group runs per setting. Raising proposals from 48 to 192 and 72 to 288 respectively, and the lists from six to ten, gave no observed failure in 512 runs per setting. The exactness proof concerns the law on success, and makes no claim that these small budgets suffice in general.

To test cases with subgroup index $k>2$, we used translated diagonal subgroups of four copies of the cyclic group of order $q=3$ or $5$. Take $K=16q$ and store six entries. With $\alpha=0$ the perturbations were $0.330$ and $0.396$, just below the critical errors $1/3$ and $2/5$. With $\alpha=1/3$ the perturbations were $0.220$ and $0.264$. Each setting used 512 paired trials. Exact and noisy decisions agreed on the final word or failure in all 2,048 pairs. Both contamination settings had two shortages on the smaller group and one on the larger.

\subsection{Full-product resampling and rare outcomes}

We tested Theorem~\ref{thm:prefix} on two rank-two processes. One copies a Bernoulli bit with probability $p$ of one. A dynamic program propagates probabilities of the counts $0,\ldots,K$ in a live subtree. If two child one counts are $a,b$, the next one probability on a live merge is
\[
       \frac{(1-p)ab}{(1-p)ab+p(K-a)(K-b)}.
\]
The next count is binomial given those counts. A zero denominator contributes to failure. We compared the full product to one random permutation of the candidates at each merge, which uses only $K$ edges and generally gives a different result. At $n=128,p=0.25$, full TV at $K=32,128,512$ was $0.2464,0.1054,0.0227$. For one random permutation the corresponding estimates were $0.2500,0.2324,0.1064$. Full values through $K=128$ used the count recursion. Other values here used 32,768 independent trees per setting.

The rare case exposes a problem that survival alone misses. At $p=0.01$ and $K=n=128$, the count recursion gives a failure probability of about $0.000143$. The desired all-one word has mass $0.01$, yet its returned probability is approximately $3.46\times10^{-26}$. Theorem~\ref{thm:prefix} is compatible with this behavior. Its bound is too large to be informative at that budget.

\paragraph{A positive hidden Markov model.}
A stationary hidden bit has probability 0.2 of one. At each transition it is refreshed from that distribution with probability 0.015. Emissions independently flip the bit with probability 0.006. There are no structural support failures. To evaluate the full-product law efficiently, factor the ratio matrix as $W_{ij}=\sum_{s=0}^1L_{is}R_{js}$ with nonnegative entries using the boundary state. Draw $s$ proportionally to $(\sum_iL_{is})(\sum_jR_{js})$, then draw the two indices independently using the corresponding factors. We verified probabilities against explicit dense tables. This shortcut uses the known benchmark model only while simulating the sampling law.

Table~\ref{tab:hmm} uses the exact target and averages over the final root draw, retaining independent trees as sampling units. For eight bits the statistic is the full word. For longer sequences we classify each half as constant zero, constant one, or nonconstant with one of four endpoint pairs. The resulting 36 classes give a population TV no larger than full TV. The plug-in estimate has upward bias for its own statistic. We also used half the trees to select an event on which the estimated sampler probability exceeds the target, then estimated the signed gap on the remaining trees. Its population value lower bounds TV for that event choice. Finite-sample estimates have sampling error.

\begin{table}[ht]
\centering\small
\caption{A positive two-state model. The independent baseline samples the correct one-site marginals. The last column reports a held-out gap and one standard error. Each row uses 8,192, 4,096 or 2,048 trees for lengths 8, 32 or 128 respectively.}\label{tab:hmm}
\medskip
\begin{tabular}{rrlrrc}
\toprule
$n$ & $K$ & Statistic & Independent TV & Plug-in TV & Held-out gap\\
\midrule
8 & 2 & Full & .7840 & .4456 & $.4423\pm .0077$\\
8 & 8 & Full & .7840 & .1261 & $.1209\pm .0035$\\
8 & 32 & Full & .7840 & .0207 & $.0146\pm .0033$\\
\midrule
32 & 8 & Projected & .9242 & .2381 & $.2372\pm .0092$\\
32 & 32 & Projected & .9242 & .1029 & $.1013\pm .0048$\\
32 & 128 & Projected & .9242 & .0175 & $.0125\pm .0037$\\
\midrule
128 & 32 & Projected & .8033 & .1662 & $.1638\pm .0071$\\
128 & 128 & Projected & .8033 & .0546 & $.0471\pm .0067$\\
128 & 512 & Projected & .8033 & .0082 & $.0072\pm .0038$\\
\bottomrule
\end{tabular}
\end{table}

The discrepancy on these events decreased as the particle count grew. There can still be errors at the level of individual words that these events miss. This example also illustrates a difference in computational cost. The experiment used a known factorization for pair selection. An oracle implementation of Theorem~\ref{thm:prefix} may need to query all $K^2$ pair scores.

\section{Relation to earlier work}\label{sec:related}
\paragraph{Counting and adaptive sampling.}
Anari, Gao and Rubinstein \cite{anari} obtain a general sampling algorithm and a randomized support-search lower bound with affine constraints. Parallel autospeculation \cite{auto} further develops the general upper bounds. The general lower bound gives a hard law without the local ratio or rank guarantee here. Lemma~\ref{lem:phase} changes the way constraints are hidden. The partition is public, the number of new equations per join is fixed, and higher levels change any answer in a given simulated batch only with small probability. The lower bound is about oracle access. With an explicit system of linear equations the construction admits direct sampling by ordinary linear algebra.

\paragraph{Masked generation.}
Work on adaptive commitments \cite{wen,forest} asks which positions can safely be unmasked together. The model here allows unlimited revisions, branching and counterfactual contexts. Zhang et al.\ \cite{revision} obtain the same order of depth for a different problem. They restrict each round to constant-depth circuits. Their lower bound forbids revision. With revision their task admits a two-round algorithm. Our bound permits unrestricted computation and revision, but limits access to the target law. Total correlation and dual total correlation give another way to price dependence \cite{zhao,wu}. Even independent copies of a correlated pair can have total correlation proportional to sequence length under a uniform bound in \eqref{eq:local}. Conditional mixing \cite{sheriff} provides a different sufficient condition. A single fair bit repeated everywhere obeys \eqref{eq:local} with $C=2$ and retains long-range information. Theorem~\ref{thm:sharp} uses unconditional sibling ratio bounds. Its lower bound permits arbitrary local computation, speculative contexts and revision. Theorem~\ref{thm:prefix} uses prefix rank and a different resampling rule.

\paragraph{Identifying a distribution.}
Zhang et al.\ \cite{joint} study coding overhead under log-loss constraints and random masks. Cai and Shi \cite{cai} relate masked-block log loss for coherent models to recovery of mode weights. Wu et al.\ \cite{projection} project black-box conditionals onto a coherent student, and Huang, Li and Montanari \cite{pointset} quantify information lost in local windows. Proposition~\ref{prop:threshold} instead fixes the largest absolute error on any single predicted probability at feasible contexts. Its threshold concerns a specific family of targets, with no promise of coherence. Proposition~\ref{prop:rob} works with the actual loss on the chains used by the algorithm. It need not give a useful bound from a randomly masked training objective.

\paragraph{Reconstructing a model.}
Kakade et al.\ \cite{kakade} include an exact conditional probability model with independent full strings available for learning. Liu and Moitra \cite{liu} learn low-rank models from conditional continuations. A continuation from an empty prefix would already furnish the sample requested here. Tensor-train cross interpolation \cite{dolgov} can also reconstruct the law with suitable nonsingular crosses. We assume no such indices. A joint tensor-train predictor \cite{kim} has a different interface. Theorems~\ref{thm:sharp} and~\ref{thm:prefix} require only probability vectors for individual positions.

\paragraph{Monte Carlo.}
The proposal and resampling algorithms build directly on Lindsten et al.\ \cite{lindsten}. Kuntz, Crucinio and Johansen \cite{kuntz} establish unbiasedness of unnormalized estimates and a finite $O(1/K)$ bound for normalized bias in Theorems 3 and 4, the latter with additional positive lower bounds on weights. Corenflos, Chopin and S\"arkk\"a \cite{dsmc} give parallel smoothing bounds and ways to avoid a full quadratic search. Product-form Monte Carlo \cite{product} studies the statistical benefits of combining independent coordinates. Pair recursions for normalizers \cite{kostov} and bounds using conditional normalizers \cite{andrieu} are also established tools. The part needed here is an explicit bound with zero weights, growing fan-in and a cost that charges only the branching vertices in \eqref{eq:antichain}. The full-product analysis uses a different recurrence that admits arbitrary rare high-weight pairs when maximal leakage is controlled.

\paragraph{Algebraic structure.}
The projection quotient is classical group-code geometry \cite{forney,graphs,kashyap}. Random subproducts were studied by Erd\H os and R\'enyi \cite{erdos}. The second-moment identity used here appears explicitly in Pak's lecture notes \cite[Lemma 3]{pak}. The sampler in Section~\ref{sec:groups} never computes an element of the quotient in coordinates. The proof uses the quotient to show how few feasible fragments suffice for the next merge. The transitive action converts successful generation to exact uniform sampling without knowing the code. This distinction matters when the only observation is a masked prediction.

\section{Limits and open questions}
Even strictly positive products can require nearly $n$ requests. For each uniform binary word $b$, let $P_b$ have independent coordinates equal to the corresponding bit of $b$ with probability $1-n^{-2}$. A single masked query reveals only its requested bit, regardless of context. Given the randomness and transcript, unqueried bits remain independent fair bits. With a cap of $q\le n$ requests, the average probability of outputting $b$ is at most $2^{q-n}$. A uniform TV bound $\epsilon$ requires at least $(1-n^{-2})^n-\epsilon$. Thus $q\ge n+\log_2(1-\epsilon-1/n)$ eventually. In particular, width $n^a$ with $a<1$ forces $\Omega(n^{1-a})$ rounds.

The sharp depth uses a known tree and bounded sibling ratios. The optimal depth under low prefix rank alone remains open. Under the ratio bound Appendix~\ref{app:pool} gives nearly linear queries for general probabilities. The group construction has the additional advantage of exact uniformity conditional on success and explicit prediction-error thresholds. The matching rule carries a different approximation guarantee. Its asymptotic exponent does not quantify practical latency.

The experiments probe exactly specified laws. The number of adaptive batches need not track wall-clock latency, especially for dense pair tables or large masks. An implementation on a learned predictor must measure the cost of scoring all hypothetical contexts and the induced bias. Neither a failed support search on a hidden affine law nor an exact conditional result on that law establishes a practical advantage on natural language.

\appendix
\section{Pooled matching at the sharp depth}\label{app:pool}
Here we prove the query guarantee of Theorem~\ref{thm:sharp}.
Write $h=\lceil\log_2 n\rceil$. Use the same ordered binary tree
and unconditional marginals as in Section~\ref{sec:main}.
\begin{theorem}\label{pool:main}
For every fixed $C\ge1$ there is a sampler for \eqref{eq:local} using
\[
 (1+o(1))\frac{\log_2 n}{\log_2\log_2 n}
 \quad\text{rounds and}\quad n^{1+o(1)}
 \quad\text{single-site queries in total}.
\]
For all sufficiently large $n$ the output law $Q$ satisfies
\[
 Q(x)\ge(1-e^{-h^2/2})P(x)\qquad\text{for every word }x.
\]
In particular $\TV(P,Q)\le e^{-h^2/2}$ and
$\KL(P\Vert Q)\le2e^{-h^2/2}$. Both resource bounds are hard caps.
\end{theorem}

\paragraph{The obstacle.}
At a split the likelihood ratio
\[
 G(x,y)=\frac{P_v(x,y)}{P_a(x)P_b(y)}
\]
can be set to zero off the product support. Independent proposals
accepted with probability $G/C$ are exact, but a constant loss in
pool size at every binary level compounds polynomially. Conversely,
reusing the same successful pairs with replacement can cause
dependencies that propagate up the tree. Here we keep each left
slot once and assign distinct right slots to the pending requests.
The relevant envelope is for the average of the pending likelihood
ratios. It can be much smaller than the worst individual ratio.

\paragraph{Related methods.}
The same tree and batch scoring apply. The closest predecessor is the permutation synthesis
argument in \cite{match} and \cite{batch}. It
uses a uniform unused index followed by a conditional partner in
an ideal process. Maximal coupling bounds the expected fraction
of changed pairs. The decoder of \cite{match} also uses posterior
index draws. A small fraction of changed pairs can still leave
the full pool far from its iid target. Here a surplus of proposals
and a changing acceptance probability give pointwise control of
a common submeasure of the full output list. The sampler needs
only ratios at available candidates.
Divide-and-conquer sequential Monte Carlo
\cite{lindsten,kuntz} and parallel particle smoothing \cite{dsmc}
combine independently drawn child pools through weighted pairs.
Ensemble rejection sampling \cite{ers} uses collections of proposals
for exact state-sequence simulation. We need many almost independent
output pairs from two almost equally sized input pools. Our control
is through domination of a retained submeasure and its one-coordinate
deficits. General parallel sampling from conditional marginals is
studied in \cite{anari,auto}. The likelihood cap in \eqref{eq:local} supplies
the concentration that is specific to this setting.

\subsection{A binary matching rule}
Write $\mu=P_a$, $\nu=P_b$ and $\pi=P_v$. On the two marginal
supports,
\begin{equation}\label{pool:means}
 0\le G\le C,\qquad
 \sum_y\nu(y)G(x,y)=1,\qquad
 \sum_x\mu(x)G(x,y)=1 .
\end{equation}
Take a list of $k$ left fragments $x_1,\ldots,x_k$ and a stream
of $K$ right fragments $y_1,\ldots,y_K$. If the supplied left
list is longer, keep its first $k$ entries. Slots are indexed even
when their values agree. Fix $H\ge1$ and set
\begin{equation}\label{pool:envelope}
 D_r=\min\{C,\ 1+3C\sqrt{H/r}\},\qquad 1\le r\le k.
\end{equation}
All $kK$ needed ratios can be tabulated before the following local
decisions.

\begin{enumerate}
\item Start with the set $R=\{1,\ldots,k\}$ of pending left slots.
\item For the next unused right fragment $y$, write $r=|R|$ and
$\bar G_R(y)=r^{-1}\sum_{i\in R}G(x_i,y)$. Assign it to slot
$i\in R$ with probability
\begin{equation}\label{pool:allocation}
 \frac{G(x_i,y)}{r\max\{D_r,\bar G_R(y)\}}\,,
\end{equation}
with the remaining probability going to discard. This is a single
categorical draw. On assignment record $(x_i,y)$ and remove $i$
from $R$. When the average exceeds the envelope the algorithm
always assigns the proposal, but our comparison will drop that path.
\item Stop successfully when no slots remain and return the $k$
pairs in left-slot order. Report failure if $K$ proposals are
exhausted first.
\end{enumerate}

Let $\suc$ be the subprobability kernel of successful outcomes of
this rule. A kernel of total mass at most one simply omits missing
outcomes. We compare it to a smaller kernel, used only in the proof.
The discarded outcomes of that comparison need never be identified
by the algorithm.

\subsection{An iid comparison that survives conditioning}\label{pool:sec:iid}

\begin{lemma}[One merge]\label{pool:one}
Assume
\begin{equation}\label{pool:budget}
 K\ge k+10C\sqrt{kH}+8CH .
\end{equation}
There is a subprobability kernel $0\le\aux\le\suc$ such that for
iid inputs on each side, independently between the sides, its
successful output submeasure
$\sigma=(\mu^{\otimes k}\otimes\nu^{\otimes K})\aux$ satisfies
\begin{align}
 \sigma&\le\pi^{\otimes k},\label{pool:dom}\\
 \sigma_i(x,y)&\ge(1-\delta_k)\pi(x,y)
   \quad\text{for every slot $i$ and pair $(x,y)$},\quad
 \delta_k=e^{-H}+k e^{-2H}.\label{pool:pin}
\end{align}
Here $\sigma_i$ is the unnormalized marginal at slot $i$.
\end{lemma}

\begin{proof}
\textbf{A comparison of transition masses.}
Fix a supported left list. At state $R$, the actual probability
of discarding a given $y$ is
\[
 d_R(y)=
 \begin{cases}
 1-\bar G_R(y)/D_r,&\bar G_R(y)\le D_r,\\
0,&\bar G_R(y)>D_r .
 \end{cases}
\]
By the first marginal identity of \eqref{pool:means},
$\sum_y\nu(y)d_R(y)\ge1-1/D_r$, since
$d_R(y)\ge1-\bar G_R(y)/D_r$. In the comparison kernel keep the
assignment probabilities unchanged when $\bar G_R(y)\le D_r$,
delete them otherwise, and multiply the discard
probability by
\[
 \alpha_R=\frac{1-1/D_r}{\sum_y\nu(y)d_R(y)}\in[0,1],
\]
using zero when both numerator and denominator vanish. The leftover
probability goes to a cemetery state and never contributes to
success. Restrict to paths completing by trial $K$. On every fixed
input pair of lists this thins the actual successful paths, hence
$\aux\le\suc$. Define $\aux=0$ on unsupported lists if necessary.
The unknown integral in $\alpha_R$ is not needed for sampling.

Under iid right inputs we can integrate the next proposal at
each step. The resulting retained masses are
\begin{align*}
 \text{discard and continue:}\quad &1-1/D_r,\\
 \text{assign value $y$ to $j\in R$:}\quad
 &\frac1{rD_r}\nu(y)G(x_j,y)
          \ind_{\{\bar G_R(y)\le D_r\}} .
\end{align*}
Dropping the indicator gives a probability transition by
\eqref{pool:means}. Thus the retained path law is the following ideal
experiment restricted to at most $K$ trials and to passing the
envelope check at \emph{accepted} steps only.
\begin{enumerate}
\item Choose a uniform random order of the left slots, independent
of their values. At remaining size $r$, spend an independent
geometric number $N_r$ of trials with success probability $1/D_r$,
counting the success.
\item At slot $j$ in that order draw its right partner independently
given the left list from $\nu(y)G(x_j,y)$.
\end{enumerate}
This follows by multiplying the integrated transition masses.
Rejected proposal values have been integrated out. In particular,
there is no assertion that the actual pending left values are iid.
With iid left inputs, ideal pairs in left-slot order are iid with
law $\pi$. Restriction proves \eqref{pool:dom}.

\smallskip\noindent\textbf{The shortage probability.}
The expected total number of trials is bounded by
\[
 \sum_{r=1}^k D_r\le k+3C\sqrt H\sum_{r=1}^k r^{-1/2}
         \le k+6C\sqrt{kH}.
\]
For a geometric variable $N$ of parameter $p\ge1/C$,
$\log\E e^{tN}$ has second derivative
$(1-p)e^t/(1-(1-p)e^t)^2\le4C^2$ on $0\le t\le1/(4C)$.
Indeed $(1-p)e^t\le (1-1/C)/(1-1/(4C))\le1-1/(2C)$.
The centered log moment generating function is at most $2C^2t^2$.
Independence and the choice
$t=\min\{1/(4C),\sqrt{H/k}/(2C)\}$ give
\[
 \Pr\left\{\sum_r(N_r-D_r)>4C\sqrt{kH}+8CH\right\}
 \le \exp\big(2kC^2t^2-t(4C\sqrt{kH}+8CH)\big)
 \le e^{-H}.
\]
By \eqref{pool:budget} this controls shortage even after conditioning
on the entire list of ideal pairs.

\smallskip\noindent\textbf{Conditioning on one output pair.}
Fix a slot $i$ and a supported value $(x,y)$ for its ideal pair.
Condition on that value and the uniform order. At an accepted step
with $r$ slots pending and current index $j$, further condition on
the current pair $(x_j,y_j)$. If $i=j$ this is already specified.
Among the pending left fragments all except possibly $i$ and $j$
are still independent $\mu$ draws. This uses independence of the
ideal pairs. We have not conditioned on success of any earlier
envelope check.

If $D_r=C$, the envelope cannot fail. Otherwise the at most two
specified terms increase the sum above its baseline $r$ by at
most $2C$. Each remaining term $G(X_\ell,y_j)$ belongs to $[0,C]$
and has mean one by the other marginal identity in \eqref{pool:means}.
For $\bar G_R(y_j)>D_r$ their sum must exceed its expectation by
at least $3C\sqrt{rH}-2C\ge C\sqrt{rH}$. Hoeffding's inequality
bounds this probability by $e^{-2H}$, also valid when there are
no random terms. Union bounding over the $k$ steps and the shortage
event proves \eqref{pool:pin}.
\end{proof}

\paragraph{Why this comparison is needed.}
A direct calculation on the pending set after a sequence of real
discard events can condition its values on substantial information.
Also, applying only a total variation estimate to the joint pool
would not control the relative deficit of a rare word. The
subprobability kernel first permits an iid comparison and then a
bound conditional on one designated output. Both will be used below.

\subsection{Recursion with dependent lists}

A submeasure $\lambda$ on $k$ slots has \emph{deficit at most $e$}
relative to a law $\mu$ if
\[
 0\le\lambda\le\mu^{\otimes k},\qquad
 \lambda_i(x)\ge(1-e)\mu(x)\quad\text{for every slot and value}.
\]
The notion does not require independence after normalization.

\begin{lemma}[Propagation]\label{pool:prop}
Let the left and right input submeasures $\lambda,\rho$ have
deficits $e_L,e_R$ relative to $\mu,\nu$ on $k,K$ slots respectively.
Then $(\lambda\otimes\rho)\aux$ has deficit at most
\begin{equation}\label{pool:err}
 \delta_k+K(e_L+e_R)
\end{equation}
relative to $\pi$. The same statement holds if the left list
originally has $K$ entries and is projected onto its first $k$.
\end{lemma}
\begin{proof}
The upper domination follows by positivity and Lemma~\ref{pool:one}.
For the lower bound write $\mu_k=\mu^{\otimes k}$ and
$\nu_K=\nu^{\otimes K}$. The lost input measure satisfies
\[
 0\le\mu_k\otimes\nu_K-\lambda\otimes\rho
 \le(\mu_k-\lambda)\otimes\nu_K+\mu_k\otimes(\nu_K-\rho).
\]
For any fixed pair of input lists $(\mathbf x,\mathbf y)$, the
kernel mass of an output with slot $i$ equal to $(x,y)$ is at most
\begin{equation}\label{pool:slot}
 \ind_{\{x_i=x\}}\,G(x,y)\sum_{t=1}^K\ind_{\{y_t=y\}} .
\end{equation}
Indeed slot $i$ must use some trial $t$. Whatever happened earlier,
the conditional assignment probability to this slot at trial $t$
is bounded by $G(x,y)$ by \eqref{pool:allocation}, since $rD_r\ge1$.
The kernel $\aux$ only removes mass. Integrating \eqref{pool:slot}
against the two terms above gives at most
$K(e_L+e_R)\mu(x)\nu(y)G(x,y)$ in total. Subtract this from
\eqref{pool:pin}. Projection to fewer left slots preserves the
domination and all remaining marginal bounds.
\end{proof}

\paragraph{Pool sizes.}
For a tree of height $h$, set $H=h^2$ and assign every node at
depth $\ell$ from the root the capacity
\[
 k_\ell=\left\lceil(1+16 C\ell\sqrt H)^2\right\rceil,\qquad
 K_* = k_h .
\]
At a leaf draw $k_\ell$ iid symbols from its marginal. At every
binary node of depth $\ell$ use the matching rule above with
$k=k_\ell$, $K=k_{\ell+1}$. These sizes meet \eqref{pool:budget}.
Indeed if $z=1+16C\ell\sqrt H$ then $\sqrt{k_\ell}\le z+1\le2z$
and the size increment is at least
$32Cz\sqrt H+256C^2H-1$. Use independent randomness and define all disjoint subtree histories even when a failure in one subtree would permit an early abort.
A failure is carried upward, and if any such failure occurs the
sampler may return a fixed word.

For analysis replace every successful merge kernel by $\aux$.
Induction and independence in disjoint subtrees show that the
resulting submeasure is dominated by the actual successful list
law at each vertex. At leaves the deficit is zero. At every
higher vertex Lemma~\ref{pool:prop} applies to the two retained
submeasures. Thus the deficit at the root is at most
\begin{equation}\label{pool:finalerr}
 E_h=(e^{-H}+K_*e^{-2H})\sum_{j=0}^{h-1}(2K_*)^j .
\end{equation}
Since $K_*=O_C(h^4)$ this is at most
$\exp(-h^2+O_C(h\log h))\le e^{-h^2/2}$ for sufficiently large $h$.
There is exactly one root slot. Hence $Q(x)\ge(1-E_h)P(x)$,
regardless of fallback. Summing the deficits gives
$\TV(P,Q)\le E_h$. Also $\KL(P\Vert Q)\le-\log(1-E_h)\le2E_h$
for $E_h\le1/2$. No additive error on the mass of a very rare
word has been converted to a relative error.

\subsection{Submitting many levels in one batch}

The binary merges themselves use only previously computed pair
scores and local randomness. We now schedule the scores. For
a fixed interval $A$ and a proposed assignment, the unconditional
marginal mass $P_A(x)$ is the product of its single-token
probabilities in interval order, each conditioned only on earlier
positions in $A$. The assignment is known before asking any
questions. All $|A|$ queries can therefore be submitted at once.
If the mass is zero, the first unsupported prefix extension has
probability zero from a supported prefix. Later null-context
answers cannot change the product. Products suffice to compute
every required $G$, using cached masses for the children.

Group $g$ consecutive binary levels at a time, starting at the root
and stopping at leaves on shorter branches. Execute the groups
bottom up. First obtain all leaf marginals in one round. In a group
with root $v$, the frontier has at most $2^g$ nodes, whose lists
are already available. For every internal binary node $w$ of the
group, enumerate concatenations using one list entry from each
frontier node below $w$. Ask the chain questions for their masses
on $w$ in the same batch. Every possible fragment that can appear
inside the group belongs to this enumeration, since the algorithm
only concatenates fragments. After the batch, perform the binary
merges in their usual order using the precomputed values. The
algorithm need not approximate a single high-arity ratio.

There are at most $K_*^{2^g}$ words scored per binary node. At any
one binary depth the intervals are disjoint, so a deterministic
bound on all queries and rounds is
\begin{equation}\label{pool:resources}
 n+n h K_*^{2^g}\quad\text{queries},\qquad
 1+\lceil h/g\rceil\quad\text{rounds}.
\end{equation}
For large $h$ take
\[
 g=\max\left\{1,\left\lfloor
       \log_2\frac{h}{(\log_2 h)^2}\right\rfloor\right\}.
\]
Then $g\sim\log_2 h$ and $2^g\log K_*=O_C(h/\log h)=o(\log n)$.
This proves Theorem~\ref{pool:main}. For finitely many small sizes one
can instead sample sequentially. The same argument allows a
polylogarithmic $C=C_n$, since $\log K_*=O(\log h)$ still holds.

\paragraph{Choosing the accuracy.}
The same round schedule works uniformly for $0<\epsilon<1$.
Put $L=\log(1/\epsilon)$ and increase $H$ to $(h+L)^2$.
The proof of \eqref{pool:finalerr} gives
$\log E_h\le -(h+L)^2+O_C(h\log(h+L))$.
Consequently $2E_h\le\epsilon$ for every sufficiently large $h$,
uniformly in $L$. Now
$\log K_*\le O_C(\log h)+2\log(1+L/h)
\le O_C(\log h)+2L/h$.
Using \eqref{pool:resources}, the total number of queries is at most
\[
 n\exp\big(O_C(h/\log h)+O(L/(\log h)^2)\big)
 = n^{1+o(1)}(1/\epsilon)^{o(1)} .
\]
The small exponents depend on $n$ and $C$ alone. This statement
counts oracle questions even for a very small requested tolerance.
It does not price the precision of arithmetic.

\paragraph{A less aggressive schedule.}
For the default $H=h^2$, one binary level per round avoids enumeration above the
$K_*^2$ pair table. The resulting cost is $O_C(n\log^9 n)$
queries in $1+h$ rounds, with the same error bound. More generally
\eqref{pool:resources} makes the tradeoff explicit. The asymptotic
leading-depth choice may be expensive at feasible sequence lengths.

\subsection{Stability under inaccurate scores}\label{pool:sec:approx}

We record an extension for total variation only. At each node $v$
let $q_v$ be the law given by a fixed table of approximate
single-site predictions multiplied along the interval chain.
The table may be inconsistent between chains. Each $q_v$ is a
probability by summing out its last symbol and working backwards.
Put $\epsilon_v=\TV(P_v,q_v)$. Use these leaf laws and the same
matching rule with scores
\[
 \widehat G_v=\min\left(C,\frac{q_v}{q_aq_b}\right)
\]
and any value in $[0,C]$ at zero denominator. No extra queries
are needed.

\begin{proposition}\label{pool:stable}
Define $\eta_v=\E_{P_a\otimes P_b}|\widehat G_v-G_v|$ at each
internal node. With the same capacities, the approximate sampler
has output law $\widehat Q$ satisfying
\begin{align}
 \eta_v&\le 2\epsilon_v+2C(\epsilon_a+\epsilon_b),\label{pool:scerr}\\
 \TV(P,\widehat Q)&\le
 K_*\sum_{v\ {\rm leaf}}\epsilon_v+
 \sum_{v\ {\rm internal}}\big(\delta_{k_{\ell(v)}}+2K_*^2\eta_v\big).
 \label{pool:apperr}
\end{align}
Here $\ell(v)$ is its depth and $\delta_k$ is as in \eqref{pool:pin}.
\end{proposition}

\begin{proof}
For \eqref{pool:scerr} we use the clipping argument from Section~\ref{sec:robust}.
At a fixed pair write $p=P_v$, $q=q_v$, $u=P_aP_b$,
$v'=q_aq_b$, $w=\widehat G_v$. The function
$t\mapsto\min(q,Ct)-wt$ is $C$-Lipschitz, vanishes at $v'$ and
$p=\min(p,Cu)$. Thus $|p-wu|\le|p-q|+C|u-v'|$.
Sum and use the product TV inequality.

For a fixed pair of lists at one merge, couple exact and approximate
categorical decisions until their first difference. For the same
pending set write $\mathbf a,\mathbf b$ for the vectors of exact and
approximate scores divided by $r D_r$. The allocation vector in
\eqref{pool:allocation} is $\mathbf a/\max(1,\|\mathbf a\|_1)$ and
similarly for $\mathbf b$. The $\ell^1$ distance of these two vectors
is at most $2\|\mathbf a-\mathbf b\|_1$ by the triangle inequality.
Adding the discard category gives TV at most the same bound.
Summing over trials and enlarging each pending set to the full
left index set in the absolute error sum bounds disagreement by
\[
 2\sum_{i=1}^k\sum_{t=1}^K
         |\widehat G_v(x_i,y_t)-G_v(x_i,y_t)|.
\]
On independent ideal child pools its expectation is $2kK\eta_v$.
By \eqref{pool:dom}--\eqref{pool:pin} the exact merge on these pools, with
failure as a separate symbol, is within $\delta_k$ in TV of
$P_v^{\otimes k}$, since the common submeasure has mass at least
$1-\delta_k$. Thus the local TV error of the approximate merge on
ideal pools is at most $\delta_k+2kK\eta_v$.

Now compare the actual approximate list at each node to its ideal
iid law, keeping failure as a separate symbol. Independence between
child subtrees and contraction under the approximate merge add at
most the two incoming TV errors to this local bound. At a leaf the
list error is at most $K_*\epsilon_v$. Iteration proves
\eqref{pool:apperr}. Mapping a final failure to a fallback is a
contraction.
\end{proof}

Each $\epsilon_v$ is bounded by the square root of half the sum of
the single-site conditional KL errors along its fixed chain, by the
chain rule and Pinsker's inequality. These errors are evaluated under
the true marginal. An average over unrelated masks need not bound
them. The precomputation batch includes many hypothetical contexts,
but the proof charges only pairs that would be read by the binary
matching rule.

\subsection{Reproduction and limitations}
The accompanying \texttt{verify\_pooling.py} checks small merges by
rational enumeration. It compares the retained kernel with the
restricted ideal experiment, verifies domination and tests
\eqref{pool:slot} even on dependent, thinned inputs. It also checks
the scheduling arithmetic and simulates a binary merge where
successful assignments can be tracked by counts. Some finite
checks deliberately lower the envelope below \eqref{pool:envelope} to
exercise the discarded branches. The concentration theorem is
not asserted for those settings. The separate script
\texttt{check\_batches.py} compares grouped scoring to direct scoring
on an eight-bit tree with hard zeros, using small artificial pools.
Both versions give the same lists and failures on 256 seeds with
each of two null-context conventions.

The proof is asymptotic and does not optimize constants. The
matching rule is sequential in local arithmetic after a batch.
All the probabilities it uses come from fixed assignments
available for parallel scoring. The theorem measures oracle calls,
not the cost of transmitting a long context, GPU memory or elapsed
time. It does not address low prefix rank without a ratio cap.

\paragraph{Relation to approximate low-rank prediction.}
The separate interpolation analysis in the supplement uses proposals dominating the required prefixes and suffixes. It distinguishes polynomial work at a stronger accuracy requirement from a finite search at the sharper average conditional divergence scale. Neither result supplies a polynomial-time implementation at the sharp tolerance and optimal depth simultaneously. In particular, the number of oracle calls and the amount of local computation must be accounted for separately.

\end{document}